\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{^{\top}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\sd}{sd}

\title{Which Rotation of a LeJEPA Embedding\\Shows the Individual Latents?}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Under known assumptions LeJEPA recovers the latent variables of its world up to an unknown rotation. The rotation can be removed by making the Jacobians of the observed variables with respect to the embedding sparse. Counting the nonzero entries is correct under mild assumptions, but in practice the count is replaced by the mean absolute entry over anchor points ($\ell_1$). We determine when this substitute fails in a family of worlds that satisfies these assumptions, for example with standard normal latents: the threshold is exact, and beyond it every minimizer is off by the arctangent of a strength ratio. We then study a change of one line, the root mean square of each entry over the anchors. It finds every latent if, for every observed variable, the products of its derivatives with respect to two different latents average to zero, unless two latents act equally strongly on every observed variable. Under the mild assumptions above this can be tested before the rotation is known, because it means that certain matrices commute. The criterion tolerates small correlations, and if noise and correlations are small, its error is at most their size times a constant that depends on the world. The standard deviation over the anchors is correct for sums of one-variable functions of independent latents, unless two latents have derivatives of equal variance in every observed variable. No criterion is always best: for effects that switch on and off, $\ell_1$ can be right where the root mean square is wrong. All theorems and propositions are proved in Lean 4.
\end{abstract}

\section{Introduction}

Joint-embedding predictive architectures learn a representation without reconstructing the input. For LeJEPA it was shown in \cite{world} that, under suitable assumptions, the embedding equals the latent variables $z$ of the world up to a rotation: $h=Qz$ with an unknown orthogonal matrix $Q$. A single coordinate of $h$ is then in general a mixture of latents.

In the method DSReg \cite{dsreg} the rotation is removed without retraining. The Jacobian of the observed variables $x$ with respect to $h$ is estimated at some anchor points, and the rotation that makes these Jacobians sparsest is chosen. The theorems of \cite{dsreg} concern the number of nonzero entries. The experiments there minimize by default a continuous substitute, the mean absolute entry ($\ell_1$). It is noted in \cite{dsreg} that the two can disagree, that $\ell_1$ sometimes returns a slightly mixed rotation, and that refining the $\ell_1$ solution by the count closes the remaining gap in a test.

We ask when a substitute is correct. Let $J_a$ be the Jacobian with respect to $h$ at anchor $a$, let $r$ run over observed variables and $i$ over columns, and let $R$ be a rotation. We compare
\begin{align*}
\ell_1:&\quad\textstyle\sum_{r,i}\operatorname{mean}_a|(J_aR\T)_{ri}|,\\
\text{root mean square:}&\quad\textstyle\sum_{r,i}\bigl(\operatorname{mean}_a(J_aR\T)_{ri}^2\bigr)^{1/2},\\
\text{standard deviation:}&\quad\textstyle\sum_{r,i}\sd_a(J_aR\T)_{ri}.
\end{align*}
The root mean square criterion is, up to a constant factor, the norm of the group lasso, with one group per observed variable and column that runs over the anchors. In code the change from $\ell_1$ is one line: \texttt{(W**2).mean(0).sqrt().sum()} or \texttt{W.std(0).sum()} in place of \texttt{W.abs().mean(0).sum()}.

\paragraph{Results.}
\begin{itemize}
\item $\ell_1$ can fail although every assumption of \cite{dsreg} holds, for example with standard normal latents. In the family of Theorem \ref{thm:l1} the threshold is exact, and the wrong angle is the arctangent of a strength ratio.
\item The root mean square finds every latent if, for each observed variable, the product of its derivatives with respect to any two different latents averages to zero over the anchors, unless two latents act equally strongly on every observed variable (Theorem \ref{thm:rms}). Under the assumptions of \cite{dsreg} the condition on the products can be tested before the rotation is known (Proposition \ref{prop:test}). Small correlations do no harm if every two latents are separated by enough observed variables that depend on only one of them (Theorem \ref{thm:robust}).
\item The standard deviation does the same for sums of one-variable functions of independent latents (Proposition \ref{prop:sd}). It cannot see linear effects.
\item With effects that switch on and off, as with a ReLU, $\ell_1$ can be right where the root mean square is wrong (Proposition \ref{prop:relu}).
\item Adding a penalty for columns that are not orthogonal to $\ell_1$ does not always help (Proposition \ref{prop:ima}).
\end{itemize}

\paragraph{Previous work.} The support criterion, its guarantee under the assumptions (A1) and (A2) below, its version for noisy Jacobians, and the observation that $\ell_1$ can return a mixed rotation are from \cite{dsreg}. The matrices $G_r$ of Section \ref{sec:setting}, their positivity under (A2), and the use of row-wise Gram matrices of the estimated Jacobians as a diagnostic that does not depend on the rotation are also in \cite{dsreg}, there to detect cancellations. As an untested baseline, joint diagonalization of the matrices $J_a\T J_a$ over the anchors is proposed there. The matrices used here are formed per observed variable instead.

For the weight matrices of infinitely many prediction tasks in place of Jacobians it is shown in \cite[Theorems 3.1 and B.5]{synergies} that the number of nonzero groups identifies the latents among all invertible linear maps, under conditions related to (A1) and (A2). The group lasso is used there as a tractable substitute for this number, without a guarantee of its own. For rotations, Theorems \ref{thm:rms} and \ref{thm:robust} give conditions under which the substitute is correct.

Sparsity of the Jacobian, measured by its support, has been used to make nonlinear independent component analysis identifiable \cite[Theorem 1]{sparsity} and to remove a rotation of Gaussianized sources \cite[Theorem 3]{sparsity}. Orthogonality of its columns is used in \cite{ima}, and in \cite[Proposition 1]{orth} it is shown to identify independent latents, at most one of them Gaussian, under further conditions. Orthogonal columns mean that the products of derivatives sum to zero over the observed variables at every $z$. In Theorem \ref{thm:rms} they average to zero over $z$ for every single observed variable. In \cite[Theorem 3.2]{dica} neither sparsity nor orthogonality is needed: the volume of the Jacobian is maximized under an $\ell_1$ bound on its rows, for observed variables that are influenced in sufficiently different ways. For weights that change along a tree of environments, counting the nonzero entries of the changes removes every invertible linear map except permutations and scalings \cite[Proposition 3.7]{tree}, if each change affects at most one latent and every latent changes at least once.

\section{Setting}\label{sec:setting}

Let $z$ have a law on $\R^d$, let $h(z)=Qz$ with $Q$ orthogonal, and let $D(z)$ be the Jacobian of the $p$ observed variables with respect to $z$, with $\E|D|^2<\infty$. Expectations may also be means over a finite set of anchors. The Jacobian with respect to $h$ is $DQ\T$, and a candidate rotation $R$ gives the matrix $D(z)U$ with $U=Q\T R\T$ orthogonal. It shows the individual latents if and only if $U$ is a \emph{signed permutation}, that is, a permutation matrix with signs. We call a criterion \emph{correct} if its minimizers are exactly the signed permutations. Determinants $1$ and $-1$ are both allowed.

Let $D_r$ be row $r$ of $D$ and $G_r=\E[D_r\T D_r]$. A latent $k$ is \emph{active} in row $r$ if $(G_r)_{kk}>0$, and $I_r$ is the set of these latents. The assumptions of \cite{dsreg} are
\begin{itemize}
\item[(A1)] no two latents are active in exactly the same rows;
\item[(A2)] in no row do the active derivatives satisfy a linear relation with constant coefficients. Equivalently, $G_r$ is positive definite on $\R^{I_r}$.
\end{itemize}
The root mean square criterion and the $\ell_1$ criterion are
\[
F(U)=\sum_r\sum_i\bigl((U\T G_rU)_{ii}\bigr)^{1/2},\qquad L(U)=\E\sum_{r,i}|(DU)_{ri}| .
\]
Each criterion in this paper takes one and the same value at all signed permutations.

\section{Results}

\begin{theorem}[When $\ell_1$ fails]\label{thm:l1}
Let $d=2$ and let $z_1,z_2$ be independent and symmetric, without atoms. Take observed variables $\alpha_r(|z_1|+\rho|z_2|)$ with $0<\rho\le1$, $\alpha_r>0$ and $A=\sum_r\alpha_r$, and variables $\beta z_1$ and $\gamma z_2$, at least one of each and all nonzero, with $B$ the sum of all $|\beta|$ and $|\gamma|$. Then $x$ determines $z$, and (A1) and (A2) hold. Put $\omega=(1+\rho^2)^{1/2}$. The $\ell_1$ criterion is correct if
\begin{equation}\label{eq:l1}
A(1+\rho)(\omega-1)<B(1+\rho-\omega),
\end{equation}
and if ``$>$'' holds, every minimizer has the angle $\arctan\rho$ to the nearest signed permutation. For $\rho=1$ the condition is $A<B/\sqrt2$. The root mean square criterion is correct for all $A$ and $B$.
\end{theorem}

With equality in \eqref{eq:l1} both kinds of matrices are minimizers, by the proof below. This case is not part of the formal proof.

\begin{theorem}[Root mean square]\label{thm:rms}
Let all $G_r$ be diagonal, that is, $\E[D_{rk}D_{rl}]=0$ for all $r$ and $k\ne l$. Then $U$ minimizes $F$ if and only if each column of $U$ is supported on latents with the same energies $(G_r)_{kk}$ in every row $r$. So $F$ is correct if and only if no two latents have the same energies in all rows. In general, groups of latents with equal energies are recovered as groups and all others individually.
\end{theorem}

The condition concerns products and not covariances: zero covariance is not enough if the derivatives have nonzero means. The theorem does not need (A1). Two latents may be active in the same rows if their strengths differ in one of them.

\begin{proposition}[A test before the rotation is known]\label{prop:test}
Let $H_r=\E[b_r\T b_r]$ with $b_r$ row $r$ of the Jacobian with respect to $h$. Under (A1) and (A2), all $G_r$ are diagonal if and only if $H_rH_s=H_sH_r$ for all $r$ and $s$. Moreover
\[
|(G_s)_{kl}|\le\max_r\frac{\|H_rH_s-H_sH_r\|}{\lambda_r}\qquad\text{for all }k\ne l,
\]
with the maximum over nonzero $H_r$, the operator norm, and $\lambda_r$ the smallest nonzero eigenvalue of $H_r$.
\end{proposition}

\begin{theorem}[Small correlations and noise]\label{thm:robust}
Let $d\ge2$. Write $a_{rk}=((G_r)_{kk})^{1/2}$ and $\bar a_r=\max_ka_{rk}$, and let $\kappa_r$ be the operator norm of the matrix of the correlations $\E[D_{rk}D_{rl}]/(a_{rk}a_{rl})$, $k\ne l$ in $I_r$, with zeros on the diagonal. Let $\sigma$ be the minimum over pairs $k\ne l$ of $\sum_r\min\{a_{rj}:j\in I_r\}$, summed over the rows in which exactly one of $k,l$ is active, and let $\sigma>0$.
\begin{itemize}
\item[(a)] If $11\,d^{3/2}\sum_r\kappa_r\bar a_r<\sigma$, all minimizers of $F$ are signed permutations.
\item[(b)] Let all expectations be means over $m$ anchors, and let the Jacobians there be known with errors $\Delta_r$ in row $r$, an $m\times d$ matrix. Put $\eta_r=|\Delta_r|_F/\sqrt m$ and $\varepsilon=\sqrt d\sum_r\bigl(\kappa_r(\sum_ka_{rk}^2)^{1/2}+2\eta_r\bigr)$. If $\varepsilon<\sigma/8$, then for every minimizer $U$ of the criterion with the noisy Jacobians there is a signed permutation such that all entries of $U$ outside its support are at most $3.42\,\varepsilon/\sigma$ in absolute value.
\end{itemize}
\end{theorem}

So for small $\varepsilon$ the error is at most linear in the size of noise and correlations, although the square root is not smooth at the zero entries. By the definition of $\sigma$, the condition $\sigma>0$ is equivalent to (A1). We did not optimize the constants.

\begin{proposition}[Where the root mean square is worse]\label{prop:relu}
Let $z$ be standard normal in $\R^2$. Take $s\ge1$ variables $\max(z_1,0)+\max(z_2,0)$ and variables $\beta z_1$ and $\gamma z_2$ as in Theorem \ref{thm:l1}. Then $\ell_1$ is correct for all $s$ and $B$. The root mean square criterion is correct if and only if $s<cB$ with
\[
c=\frac{\sqrt2-1}{\sqrt2-(\sqrt{1.5}+\sqrt{0.5})/\sqrt2}=8.5957\ldots
\]
\end{proposition}

The two derivatives of a shared variable are 0 or 1 here, so their product has a positive mean. The $\ell_1$ criterion profits from anchors at which only one latent acts, and second moments do not see them.

\begin{proposition}[Standard deviation]\label{prop:sd}
Let $x_r=\sum_i\varphi_{ri}(z_i)$ with independent $z_i$ that have densities, $\varphi_{ri}$ locally absolutely continuous and $\varphi_{ri}'(z_i)$ square integrable. The standard deviation criterion is correct if and only if no two latents have the same variances $\Var\varphi_{ri}'(z_i)$ in all rows $r$. In particular at most one latent may act on $x$ only through affine functions.
\end{proposition}

In \cite[Appendix B]{dsreg} it is asked which latents are recovered by the contrast of independent mechanism analysis \cite{ima},
\[
c(U)=\E\Bigl[\tfrac12\sum_i\log(U\T MU)_{ii}-\tfrac12\log\det M\Bigr],\qquad M=D\T D,
\]
and by a term that penalizes both columns that are not orthogonal and shared support. We take the sum with $\ell_1$ as such a term.

\begin{proposition}[Adding orthogonality]\label{prop:ima}
Take $s\ge1$ variables $|z_1|+|z_2|$ and variables $\beta z_1,\gamma z_2$ as in Theorem \ref{thm:l1} with $|\beta|,|\gamma|\le1$. If $s>B/\sqrt2$, then for every $\lambda\ge0$ the criterion $\ell_1+\lambda c$ is smaller at 45 degrees than at the truth, while the root mean square criterion alone is correct.

If the columns of $D(z)$ are orthogonal and nonzero for almost every $z$, the contrast alone is correct if and only if there is no pair of columns whose lengths are equal almost everywhere.
\end{proposition}

The second part is the classical uniqueness condition of joint diagonalization, given in \cite{dsreg} for that method.

\section{Proofs}

\begin{proof}[Proof of Theorem \ref{thm:rms}]
The numbers $P_{ki}=U_{ki}^2$ form a doubly stochastic matrix, and $(U\T G_rU)_{ii}=\sum_kP_{ki}g_{rk}$ with $g_{rk}=(G_r)_{kk}$. The square root is strictly concave on $[0,\infty)$, so $(\sum_kP_{ki}g_{rk})^{1/2}\ge\sum_kP_{ki}g_{rk}^{1/2}$. Summing over $i$ and $r$ gives $F(U)\ge F(I)$, with equality if and only if for all $r$ and $i$ the numbers $g_{rk}$ agree on $\{k:U_{ki}\ne0\}$. If no two latents have equal energies in all rows, every column has one nonzero entry, and $U$ is a signed permutation. In general, the columns supported in a group $K$ of equal latents are orthonormal in $\R^K$, so there are at most $|K|$ of them, and as all $d$ columns are distributed over the groups, exactly $|K|$. If a group has at least two elements, a rotation by 45 degrees in the plane of two of them is a minimizer.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:l1}]
The linear variables determine $z$. The matrices $G_r$ are diagonal, since the signs of $z_1$ and $z_2$ are independent and fair, and they are positive on the active latents. A variable $\beta z_1$ shows that the two latents are not active in the same rows. So (A1) and (A2) hold, no two latents have equal energies, and Theorem \ref{thm:rms} applies to the root mean square criterion.

For $\ell_1$, reflections and swaps of the columns allow the angle $t\in[0,\pi/4]$, since the two derivatives of a shared row are $\alpha_r(e_1,\rho e_2)$ with independent fair signs $e_1,e_2$. Write $\mathsf c=\cos t$ and $\mathsf s=\sin t$. A row that sees one latent with strength $\beta$ contributes $|\beta|(\mathsf c+\mathsf s)$. As $\E|e_1x+e_2y|=\max(|x|,|y|)$, a shared row contributes $\alpha_r[\max(\mathsf c,\rho\mathsf s)+\max(\mathsf s,\rho\mathsf c)]$. So
\[
L=\begin{cases}A(1+\rho)\,\mathsf c+B(\mathsf c+\mathsf s),&\tan t\le\rho,\\(A+B)(\mathsf c+\mathsf s),&\tan t\ge\rho.\end{cases}
\]
The second piece increases strictly and the first is strictly concave. Hence a minimum is at $t=0$ or $t=\arctan\rho$ and nowhere else. The values are $A(1+\rho)+B$ and $(A+B)(1+\rho)/\omega$. The first is smaller if and only if $A(1+\rho)(\omega-1)<B(1+\rho-\omega)$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:test}]
We have $H_r=QG_rQ\T$, so the commutators have equal norms in both coordinates, and diagonal matrices commute. Let $k\ne l$. By (A1) some row $r$ contains one of them, say $k$, and not the other. Then $G_re_l=0$, so $(G_rG_s-G_sG_r)e_l=G_rG_se_l$. By (A2), $G_r$ acts on $\R^{I_r}$ with smallest eigenvalue $\lambda_r$ and vanishes on its complement, so $|G_rG_se_l|\ge\lambda_r|(G_s)_{kl}|$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:robust}]
Let $P_{ki}=U_{ki}^2$, $N_r(U)=\sum_i(\sum_kP_{ki}a_{rk}^2)^{1/2}$ and $F_0=\sum_rN_r$, the criterion without correlations.

\emph{Growth of $F_0$.} Let $e_i=1-\max_kP_{ki}$, let $\tau$ be the largest $|U_{ki}|$ that is not the chosen largest entry of its column $i$, $q_{ri}=\sum_{k\in I_r}P_{ki}$ and $\mu_r=\min\{a_{rj}:j\in I_r\}$. Since $\sum_iP_{ki}=1$, we have $F_0(U)-F_0(I)=\sum_{r,i}\delta_{ri}$ with $\delta_{ri}=(\sum_kP_{ki}a_{rk}^2)^{1/2}-\sum_kP_{ki}a_{rk}$. By the Cauchy--Schwarz inequality $\sum_kP_{ki}a_{rk}\le q_{ri}^{1/2}(\sum_kP_{ki}a_{rk}^2)^{1/2}$, and $\sum_kP_{ki}a_{rk}^2\ge\mu_r^2q_{ri}$, so
\begin{equation}\label{eq:one}
\delta_{ri}\ge q_{ri}^{1/2}(1-q_{ri}^{1/2})\mu_r\ge\tfrac12\mu_rq_{ri}(1-q_{ri}).
\end{equation}
Here $2q_{ri}(1-q_{ri})$ is the sum of $P_{ki}P_{li}$ over ordered pairs $(k,l)$ of which exactly one is active in row $r$; we say that $r$ separates them. Summing over $r$,
\begin{equation}\label{eq:two}
F_0(U)-F_0(I)\ge\frac\sigma4\sum_i\Bigl(1-\sum_kP_{ki}^2\Bigr)\ge\frac\sigma4\sum_ie_i.
\end{equation}
If all $e_i<\frac12$, the largest entry of each column $i$ is in a unique row $k(i)$, and $i\mapsto k(i)$ is injective because the rows of $P$ sum to 1. Then
\begin{equation}\label{eq:three}
F_0(U)-F_0(I)\ge(1-1/\sqrt2)\,\sigma\tau.
\end{equation}
To see this let $\tau=|U_{li}|$ with $l\ne k(i)$, and let $r$ separate $l$ and $k(i)$. If $l\in I_r$ and $k(i)\notin I_r$, then $\tau^2\le q_{ri}<\frac12$, and \eqref{eq:one} gives $\delta_{ri}\ge(1-1/\sqrt2)\mu_r\tau$. If $k(i)\in I_r$ and $l\notin I_r$, use $\sum_jq_{rj}=|I_r|=\#\{j:k(j)\in I_r\}$: the sum of $q_{rj}$ over $j$ with $k(j)\notin I_r$ equals the sum of $1-q_{rj}$ over the other $j$, which is at least $1-q_{ri}\ge\tau^2$. All these $q_{rj}$ are below $\frac12$, so by \eqref{eq:one} $\sum_j\delta_{rj}\ge(1-1/\sqrt2)\mu_r\sum_jq_{rj}^{1/2}\ge(1-1/\sqrt2)\mu_r\tau$, with sums over $j$ with $k(j)\notin I_r$. Sum over the rows that separate $l$ and $k(i)$.

\emph{Part (b).} With $T_r=\sum_ka_{rk}^2$, the number $u\T G_ru$ lies between $(1-\kappa_r)_+$ and $1+\kappa_r$ times $\sum_ka_{rk}^2u_k^2$. So the criterion $F$ with exact Jacobians satisfies $F(U)\ge\sum_r(1-\kappa_r)N_r(U)$, and $F(I)=F_0(I)$. The errors enter through norms of $m$-vectors: $|(D_r+\Delta_r)u|$ and $|D_ru|$ differ by at most $|\Delta_ru|$, and $\sum_i|\Delta_ru_i|\le\sqrt d\,|\Delta_r|_F$ for the columns $u_i$ of $U$. So the noisy criterion differs from $F$ by at most $\sqrt d\sum_r\eta_r$. As $N_r\le(d\,T_r)^{1/2}$, a minimizer $U$ of the noisy criterion has $F_0(U)-F_0(I)\le\varepsilon$. By \eqref{eq:two} all $e_i\le4\varepsilon/\sigma<\frac12$, and \eqref{eq:three} gives $\tau\le\varepsilon/((1-1/\sqrt2)\sigma)\le3.42\,\varepsilon/\sigma$.

\emph{Part (a).} Let $F(U)\le F(I)$. As in (b) without noise, $F_0(U)-F_0(I)\le\sum_r\kappa_r(d\,T_r)^{1/2}\le d\sum_r\kappa_r\bar a_r<\sigma/8$, so all $e_i<\frac12$. Relabel such that $k(i)=i$. Fix $r$ and $i$, let $u$ be column $i$ and $v$ the same column with entry $i$ set to 0, and put $x=\sum_ka_{rk}^2u_k^2$, $y=u\T G_ru-x$ and $w=(\sum_ka_{rk}^2v_k^2)^{1/2}\le\bar a_re_i^{1/2}$. If $i\notin I_r$, then $|y|\le\kappa_rw^2$ and $x=w^2$. If $i\in I_r$, then $|y|\le2\kappa_r|u_i|a_{ri}w+\kappa_rw^2$ and $x^{1/2}\ge\max(|u_i|a_{ri},w)$. So $|(x+y)^{1/2}-x^{1/2}|\le|y|/x^{1/2}\le3\kappa_rw$ in both cases (and it is 0 if $x=0$). As $e_i^{1/2}\le(d-1)^{1/2}\tau$, the sum over $i$ and $r$ gives $|F(U)-F_0(U)|\le3d^{3/2}\tau\sum_r\kappa_r\bar a_r\le\frac3{11}\sigma\tau$. With \eqref{eq:three}, $F(U)-F(I)\ge(0.292-0.273)\,\sigma\tau$, which is positive unless $\tau=0$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:relu}]
(A1) and (A2) hold and $x$ determines $z$. The derivatives of a shared row are $(1,1)$, $(1,0)$, $(0,1)$ and $(0,0)$ with probability $\frac14$ each. For $\ell_1$ and $t\in[0,\pi/4]$, with $\mathsf c=\cos t$ and $\mathsf s=\sin t$, a shared row contributes $\frac14[2\mathsf c+2(\mathsf c+\mathsf s)]=\mathsf c+\mathsf s/2$, and the same for $-t$. This is concave with the value 1 at 0 and a value above $1.06$ at 45 degrees, so it is smallest at 0 only, and so is $B(\mathsf c+\mathsf s)$.

For the root mean square, $G_r$ has the diagonal $\frac12$ and the off-diagonal $\frac14$ in a shared row. With $v=|\sin2t|$ the criterion is
\[
\frac s{\sqrt2}\bigl[(1+v/2)^{1/2}+(1-v/2)^{1/2}\bigr]+B(1+v)^{1/2}.
\]
It is strictly concave in $v\in[0,1]$, so its minimum is at $v=0$ or $v=1$ only. Comparing the two values gives $s\bigl(\sqrt2-(\sqrt{1.5}+\sqrt{0.5})/\sqrt2\bigr)<B(\sqrt2-1)$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:sd}]
The derivatives $D_{ri}=\varphi_{ri}'(z_i)$ are independent over $i$, so the covariance matrix of row $r$ is diagonal with the entries $\Var\varphi_{ri}'(z_i)$. The criterion is $F$ with the covariance matrices in place of $G_r$, and the proof of Theorem \ref{thm:rms} applies. A latent that acts only through affine functions has the variance 0 in all rows.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:ima}]
Let $b_1$ and $b_2$ be the sums of the squares of the $\beta$ and of the $\gamma$. The matrix $M$ has the diagonal $s+b_1$, $s+b_2$ and the off-diagonal entries $\pm s$. At the truth the product of the diagonal entries is $(s+b_1)(s+b_2)$. At 45 degrees it is $(s+(b_1+b_2)/2)^2-s^2$ for either sign, and the second minus the first is $((b_1-b_2)/2)^2-s^2$. As the strengths are at most 1, $|b_1-b_2|<B<\sqrt2\,s$, so $c$ is smaller at 45 degrees. By the proof of Theorem \ref{thm:l1} with $\rho=1$, so is $\ell_1$. The root mean square criterion is correct by Theorem \ref{thm:l1}.

For orthogonal columns $c\ge0$ by Hadamard's inequality, with equality if and only if $U\T MU$ is diagonal almost everywhere. In that case the columns of $D$ in the support of a column of $U$ have equal length almost everywhere, since $M$ is diagonal and each column of $U$ is an eigenvector of $M$. If there is no pair of columns of $D$ with lengths equal almost everywhere, each column of $U$ therefore has one nonzero entry. Conversely, if two columns of $D$ have equal length almost everywhere, rotating them by 45 degrees leaves $c=0$.
\end{proof}

\begin{remark}
The proof of Theorem \ref{thm:rms} is the usual concavity argument for joint diagonalization, and any strictly concave function can replace the square root. For $-t^2$ it gives joint diagonalization of the $G_r$. That criterion is smooth, but it has no analogue of Theorem \ref{thm:robust}(a). If $d=2$, one row has $(G_r)_{11}\ne(G_r)_{22}$ and $(G_r)_{12}\ne0$, and all others see one latent only, the derivative of $\sum_r\sum_i(U\T G_rU)_{ii}^2$ along rotations at the truth is a nonzero multiple of $(G_r)_{12}((G_r)_{11}-(G_r)_{22})$. So the truth is not optimal, however many rows of the second kind there are.
\end{remark}

\section{A small test}

We take two standard normal latents, 20 observed variables $f(z_1)+f(z_2)$, $b$ variables $f(z_1)$, and one variable each for $z_1$ and $z_2$ alone. The Jacobians are estimated at 200 anchors from 5000 samples with noise of standard deviation $0.01$, by a ridge regression on the 40 nearest neighbours. Table \ref{tab:test} shows the median over 5 repetitions of the angle between the rotation found and the truth. The worst possible angle is 45 degrees.

\begin{table}[ht]
\centering
\begin{tabular}{lrrrr}
\toprule
$f$ & $b$ & $\ell_1$ & root mean square & standard deviation\\
\midrule
absolute value & 5 & \textbf{45.0} & 0.1 & 0.0\\
absolute value & 1 & \textbf{45.0} & 0.0 & 0.1\\
absolute value & 0 & \textbf{45.0} & 0.1 & \textbf{39.1}\\
square & 5 & 0.3 & 0.1 & 0.1\\
square & 1 & 0.8 & 0.1 & 0.1\\
square & 0 & \textbf{14.1} & 0.1 & \textbf{15.0}\\
ReLU & 5 & 0.1 & 0.1 & 0.0\\
ReLU & 1 & 0.1 & 0.2 & 0.1\\
ReLU & 0 & 0.1 & \textbf{38.0} & \textbf{31.6}\\
$\tanh(2z)$ & 5 & 0.1 & 0.1 & 0.1\\
$\tanh(2z)$ & 1 & 0.1 & \textbf{42.9} & 0.2\\
$\tanh(2z)$ & 0 & 0.2 & \textbf{42.6} & \textbf{38.7}\\
\bottomrule
\end{tabular}
\caption{Angle to the truth in degrees, median over 5 repetitions. Values above 10 degrees in bold.}
\label{tab:test}
\end{table}

These worlds are built to separate the criteria. In several benchmarks of \cite{dsreg} $\ell_1$ is already near the ceiling. In others a gap remains, and for one of them (mean correlation $0.90$ with exact Jacobians) it is attributed in \cite{dsreg} to the $\ell_1$ relaxation. Whether the change helps there was not tested.

\paragraph{How to use the criteria.} Compute the matrices $H_r$ of Proposition \ref{prop:test}. With estimated Jacobians set their eigenvalues at the level of the noise to zero first, since the bound of the proposition divides by the smallest nonzero eigenvalue. If the matrices commute up to noise, use the root mean square. If only their centred versions, the covariance matrices of the $b_r$, commute, the standard deviation is the candidate. This is safe only if (A1) and (A2) also hold for the derivatives minus their means, and commuting alone does not show that: linear effects vanish after centring, and in the rows ``absolute value, $b=0$'' and ``square, $b=0$'' the centred matrices commute and the criterion still fails. If neither commutes, our results give no reason to leave $\ell_1$, or the count of \cite{dsreg}, which needs no such condition and, with a threshold, tolerates noise \cite[Theorem 3]{dsreg}. In small dimension it costs little to run all three. If the rotations found differ by more than order and signs, at most one of them is right. Agreement proves nothing. For gradient descent, add a tiny constant under the square root. Unlike $\ell_1$, the other two criteria are not averages over the anchors, so the unbiased sampling of anchors in \cite{dsreg} does not carry over.

\section{Formal proof}

Theorems \ref{thm:l1}, \ref{thm:rms} and \ref{thm:robust} and Propositions \ref{prop:test}, \ref{prop:relu}, \ref{prop:sd} and \ref{prop:ima} are proved in Lean 4 \cite{lean} with the library Mathlib \cite{mathlib}. The remark, the test in Table \ref{tab:test} and the advice on the use of the criteria are not part of the formal proof.

In the formal statements $z$ has any probability law, and means over $m$ anchors are the uniform law on $m$ points. In Theorems \ref{thm:rms} and \ref{thm:robust} and Proposition \ref{prop:test} the Jacobian is any square integrable matrix function, and in the second part of Proposition \ref{prop:ima} any measurable one. Elsewhere it is the derivative of $x$ where that exists, which is almost everywhere. The angle in Theorem \ref{thm:l1} is the largest angle between matching columns, minimized over all signed permutations, and it is also proved that a minimizer exists. The contrast in Proposition \ref{prop:ima} is an expectation with values in $[0,\infty]$, with $-\log0=\infty$ where $\det M=0$. For each result there are formal examples that satisfy its assumptions.

No unproved hypothesis is assumed, and the proofs use only the three standard axioms of Lean (propositional extensionality, choice and the soundness of quotients). They were checked with Lean 4.36.0-rc1 and Mathlib at revision \texttt{d875a8de}. The repository \url{https://github.com/ssenge/LAIF} contains them in the folder \texttt{laif/lejepa-latent-rotation-criteria}, together with a program that checks the thresholds and angles of Theorem \ref{thm:l1} and Proposition \ref{prop:relu}, tests Theorem \ref{thm:rms} on random tables and prints Table \ref{tab:test}.

\section{Scope}

All statements assume $h=Qz$ exactly, and those on correctness concern global minimizers over rotations. How well an optimizer finds them, and how well $h=Qz$ holds for a trained encoder, is not treated. Nothing here was run on trained encoders or on the benchmarks of \cite{dsreg}. The test of Proposition \ref{prop:test} relies on (A1) and (A2). Without them matrices $H_r$ that do not commute still rule out diagonal $G_r$, but commuting ones do not confirm them: if $z$ is standard normal, a rotated world gives the same $x$ and $h$, and its $G_r$ are in general not diagonal. To evaluate $\varepsilon/\sigma$ from estimated Jacobians at the rotation found, first set the small columns of each row to zero and count them in $\eta_r$, since otherwise every latent is active everywhere and $\sigma=0$. A small value then shows that all optima lie near this rotation, within the bound of Theorem \ref{thm:robust}, not that it is the true one.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from Anthropic, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}